\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.08in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Totally Real Base Change for Hilbert Modular Forms via Integral Spectral Projectors},
 pdfauthor={Sayed Barez},
 pdfsubject={Hilbert modular forms, base change and congruences}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[prop]{Remark}
\newcommand{\Q}{\mathbb Q}

\newcommand{\C}{\mathbb C}

\newcommand{\A}{\mathbb A}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\Qb}{\overline{\mathbb Q}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\PSL}{\mathrm{PSL}}

\newcommand{\St}{\mathrm{St}}

\newcommand{\WD}{\mathrm{WD}}

\newcommand{\qfr}{\mathfrak q}
\newcommand{\pfr}{\mathfrak p}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\rec}{rec}
\DeclareMathOperator{\Gal}{Gal}

\DeclareMathOperator{\Sym}{Sym}

\allowdisplaybreaks[2]
\title{Totally Real Base Change for Hilbert Modular Forms\\[2pt]via Integral Spectral Projectors}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Let $L/K$ be a finite extension of totally real number fields. We construct the base change to $L$ of a prescribed cuspidal representation of $\mathrm{GL}_2(\mathbb A_K)$ whose archimedean components are essentially discrete series of weights at least two. We allow mixed parity and impose no normality or solvability condition on $L/K$. The local parameters agree by restriction at every place, including the monodromy operators at finite places. The main step is a connectivity theorem for congruences in a definite quaternionic Hecke module. A disconnected congruence graph would give an integral spectral projector whose diagonal entries, at every complex embedding, lie in $[0,1]$. Two auxiliary dihedral types and a common Steinberg condition at the dyadic places allow automorphy to pass across every edge. We treat general weights by reduction on a norm-one group and quadratic descent.
\end{abstract}

\section{Introduction}

Let $K$ be a totally real number field. For a finite extension
$L/K$ of totally real fields we ask for base change of a given
Hilbert cusp form. The starting representation is fixed before
the extension is chosen. At a place $w$ of $L$ above $v$ of $K$
we use the local Langlands correspondence in its unitary
normalization. At finite places we view a parameter as a
Frobenius-semisimple Weil--Deligne representation, retaining its
nilpotent operator.

\begin{thm}\label{th:main}
Let $\pi$ be a cuspidal automorphic representation of
$\GL_2(\A_K)$ with essentially discrete series of weights
$k_v\ge2$ at all real places. For any finite totally real extension
$L/K$ there is a unique cuspidal automorphic representation
$\Pi$ of $\GL_2(\A_L)$ such that
\begin{equation}\label{eq:target}
                \rec_{L_w}(\Pi_w)
                    \simeq \rec_{K_v}(\pi_v)|_{W'_{L_w}}
                         \qquad(w\mid v)
\end{equation}
at every place. If $\pi$ is non-CM then $\Pi$ is non-CM.
\end{thm}

At an unramified place of residue degree $f$, the two Satake
parameters are raised to the $f$th power. At ramified places the
assertion includes the inertia action and monodromy. The weights
may have different parities. Neither weight-one limits of discrete
series nor Maass forms are included.

\begin{cor}\label{cor:sym}
For non-CM $\pi$ as above and every $a\ge1$, there is a cuspidal
automorphic representation $\Pi_a$ of $\GL_{a+1}(\A_L)$ with
\[
           \rec_{L_w}(\Pi_{a,w})
                   \simeq \Sym^a\bigl(\rec_{K_v}(\pi_v)|_{W'_{L_w}}\bigr)
\]
at all places.
\end{cor}
\begin{proof}
Apply Newton--Thorne \cite[Theorem~6.5(1)]{nt} over $L$ to the
non-CM representation in Theorem~\ref{th:main}.
\end{proof}

\subsection*{Congruences and the prescribed source}

Arthur and Clozel \cite[Chapter~III]{ac} give the cyclic base
change and descent used below. Our approach to arbitrary totally
real extensions follows the strategy of propagating automorphy
through congruences developed by Dieulefait and Pacetti
\cite[\S\S4--6]{dp}. The issue is to produce a chain on which
\emph{every} step transmits the desired base change, including
when the congruence characteristic is small.

First suppose the input has parallel weight two and finite-order
central character. We make an auxiliary solvable change $F/K$
and set $J=FL$. Over $F$ we modify the given form and a form
coming from one elliptic curve by congruences. Both enter a single
finite space of scalar-valued forms on a definite quaternion
algebra. We use two graphs on this space. The first records nonzero
entries of the spherical Hecke operators in the double-coset basis.
The second records congruences of their eigenvalue systems. An
integral spectral projector transfers connectivity from the first
graph to the second.

The arithmetic choices precede this linear algebra. Two local types
are imposed with four distinct exceptional rational primes. At
least one of the types survives every reduction and remains visible
over $J$. At the dyadic places a common special representation puts
the whole graph in the scope of a nearly ordinary lifting theorem.
The graph can then be traversed from the elliptic curve to the
given form, and solvable descent removes the auxiliary field.

For general weights we first obtain a projective residual
congruence by restricting a quaternionic form to the norm-one
group. Over a CM field a character corrects the projective
ambiguity. The weight-two theorem supplies a modular witness
over the prescribed destination. A final family of quadratic
descents determines the signs at the finite places.

\section{An integral projector criterion}\label{sec:projector}

Let $E$ be a number field, and let $(T_i)_{i\in I}$ be a commuting
family in $M_n(\OO_E)$. Suppose that after each embedding
$E\hookrightarrow\C$ the operators are self-adjoint for a common
positive diagonal Hermitian form. The form may depend on the
embedding. Enlarge $E$ to contain the joint eigenvalues. A finite
extension suffices, since the algebra spanned by products of the
operators has dimension at most $n^2$ and is generated by a finite
subfamily.

Join two coordinate indices $x,y$ if $(T_i)_{xy}\ne0$ for some $i$.
This gives an undirected graph by self-adjointness. On the set
$\Sigma$ of distinct joint eigencharacters join $\lambda,\mu$ if
there exists a finite prime $\pfr$ of $E$ with
\begin{equation}\label{eq:cong}
                  \lambda(T_i)\equiv\mu(T_i)\pmod{\pfr}
                                    \qquad(i\in I).
\end{equation}
The eigenvalues are algebraic integers since the matrices are
integral. The prime in \eqref{eq:cong} is common to all operators
on one edge and may vary between edges.

\begin{thm}[Integral spectral projector]\label{th:projector}
If the coordinate graph is connected, then the congruence graph
on $\Sigma$ is connected. Any two eigencharacters can be joined
by at most $n-1$ edges.
\end{thm}
\begin{proof}
Suppose $\Sigma=\Sigma_1\sqcup\Sigma_2$ is a nontrivial cut with
no edge across it. Let $P$ be the projection onto the sum of the
joint eigenspaces on side one, with kernel the sum on side two.
The eigenspace decomposition exists over $E$ by simultaneous
diagonalization. Fix a finite prime $\pfr$ of $E$. For each
$\lambda\in\Sigma_1$, $\mu\in\Sigma_2$ choose an operator
$T_{\lambda\mu}$ separating the two eigenvalues modulo $\pfr$.
Define
\[
   P_\lambda=\prod_{\mu\in\Sigma_2}
       \frac{T_{\lambda\mu}-\mu(T_{\lambda\mu})\,\mathrm{Id}}
            {\lambda(T_{\lambda\mu})-\mu(T_{\lambda\mu})}.
\]
All denominators are units of $\OO_{E,\pfr}$. On the $\lambda$
eigenspace $P_\lambda$ is the identity and on side two it is zero.
Consequently
\begin{equation}\label{eq:integral}
                 P=\mathrm{Id}-\prod_{\lambda\in\Sigma_1}
                                  (\mathrm{Id}-P_\lambda)
                       \in M_n(\OO_{E,\pfr}).
\end{equation}
The choices in the formula may depend on $\pfr$, but its action
on every joint eigenspace is fixed. Intersecting over all finite
primes gives $P\in M_n(\OO_E)$.

Every complex embedding carries $P$ to an orthogonal projector for
the corresponding diagonal metric, as is seen by transporting a
joint eigenbasis. Thus every conjugate of $P_{xx}$ belongs to
$[0,1]$. If $P_{xx}\ne0$, its absolute norm is a positive integer
at most one, forcing every conjugate to equal one. Hence
$P_{xx}\in\{0,1\}$. Since the coordinate vectors are orthogonal,
\[
              \|Pe_x\|^2=P_{xx}\|e_x\|^2,\qquad
              \|(\mathrm{Id}-P)e_x\|^2=(1-P_{xx})\|e_x\|^2 .
\]
The projector fixes or kills each coordinate vector. Its diagonal
values agree across every edge by commutation with all $T_i$.
Connectivity makes $P$ scalar, a contradiction. Finally
$|\Sigma|\le n$ and a shortest path has no repeated vertex.
\end{proof}

\begin{remark}\label{rem:two}
The localization at two is essential. For the adjacency matrix of
a path on three vertices one has
\[
             T=\begin{pmatrix}0&1&0\\1&0&1\\0&1&0\end{pmatrix},
       \qquad \frac{T^2}{2}=
             \begin{pmatrix}1/2&0&1/2\\0&1&0\\1/2&0&1/2\end{pmatrix}.
\]
This is a nontrivial commuting orthogonal projector integral at
all odd primes. The eigenvalues $0,\sqrt2,-\sqrt2$ coalesce above
two. Omitting that congruence characteristic would lose connectivity.
\end{remark}

\section{Transport of automorphy in weight two}\label{sec:transport}

For a number field $F$ put $G_F=\Gal(\overline F/F)$. We use
compatible systems in the normalization of Barnet-Lamb, Gee,
Geraghty and Taylor \cite[Theorem~2.1.1]{blggt}, abbreviated
BLGGT. Fix a coefficient prime $p$ and an identification
$\iota:\Qb_p\simeq\C$. For a regular algebraic polarized cusp
$\sigma$ on $\GL_2$ the representation $r_{\sigma,\iota}$ satisfies,
at $v\nmid p$,
\begin{equation}\label{eq:llc}
   \iota\WD(r_{\sigma,\iota}|_{G_{F_v}})^{\mathrm{F\text{-}ss}}
                \simeq\rec_{F_v}(\sigma_v\otimes|\det|_v^{-1/2}).
\end{equation}
The norm twist commutes with restriction. In parallel weight two
with finite-order center the Hodge--Tate numbers are $0,1$ when
the cyclotomic character $\eps_p$ has weight $-1$. At a good place
the trace of geometric Frobenius is $q_v^{1/2}(a_v+b_v)$ for
unitary Satake parameters $a_v,b_v$, where $q_v$ is the residue
cardinality. For lifting in the conventions of Breuil--Diamond
and Allen we work with the dual
$\rho_{\sigma,\iota}=r_{\sigma,\iota}^\vee$, whose determinant is
$\eps_p$ times a finite character and equals $\eps_p$ for trivial
center. We dualize both sides of each comparison together.

\subsection{Solvable auxiliary fields and all-place matching}

A non-CM regular algebraic Hilbert cusp has strongly irreducible
two-dimensional representations, meaning that every restriction
to an open subgroup is absolutely irreducible
\cite[discussion preceding Lemma~2.2]{nt}. For all but finitely
many rational primes $p$ the residual image contains a conjugate
of $\SL_2(\F_p)$ \cite[Corollary~2.3]{dd}. This inclusion persists
on a fixed extension of degree less than $p$. Indeed the image
acts on the cosets of the restricted image. Each elementary
unipotent of order $p$ acts trivially on fewer than $p$ letters,
and these unipotents generate $\SL_2(\F_p)$. For $p>3$ the group
is perfect, so it also survives passage to a normal subgroup
with solvable quotient.

For a solvable Galois extension of totally real fields,
\cite[Lemma~2.2.2]{blggt} gives ascent and descent of automorphy
for a polarized representation that remains irreducible upstairs.
In dimension two over a totally real field the determinant supplies
the multiplier. We use descent for the specified Galois
representation, thereby fixing the possible descent twist.

For a totally real extension $J/F$ say a weight-two cusp $\sigma$
\emph{admits transfer to $J$} if it has a cuspidal base change
satisfying \eqref{eq:target}. For a strongly irreducible system
it suffices that one prescribed restriction $r_{\sigma,\iota}|_{G_J}$
be automorphic. Indeed it then matches a cusp over $J$ at almost
all places by \eqref{eq:llc}. To check a given remaining finite
place, choose another coefficient prime away from it. The common
good polynomials identify the two semisimple representations there
by Chebotarev and Brauer--Nesbitt. Apply \eqref{eq:llc} at the
desired place, including its nilpotent operator. At infinity the
labeled weights and finite-order central character give the
weight-two discrete series. The resulting cusp is non-CM by strong
irreducibility. This comparison also applies over CM fields for
regular polarized systems, with the archimedean labels and purity
determining the parameters.

\subsection{Odd residual characteristic}

We specify both uses of Breuil--Diamond
\cite[\S3.1 and Th\'eor\`eme~3.2.2]{bd}. Let $F$ be totally real
and $p>2$. In the dual convention let $\bar\rho$ be modular and
absolutely irreducible on $G_{F(\zeta_p)}$. If $p=5$ require that
the projective image on this subgroup be different from
$\PSL_2(\F_5)$. In all our uses at five we obtain an element of
order greater than five. Enlarge the coefficient and residue fields
as needed. Modularity here permits a Hilbert eigenform of arbitrary
weight and level.

Fix a lift $\psi$ of the determinant with $\psi\eps_p^{-1}$ of
finite order. Take a finite set of places containing those over
$p$ and all ramification of $\bar\rho,\psi$. At each chosen place
prescribe the Weil--Deligne type of an actual local lift, namely
inertia together with monodromy up to isomorphism, with determinant
$\psi$ on inertia. Above $p$ the lifts must be potentially
semistable of parallel weight two, with the potentially ordinary
subset specified. At these ordinary places and at places away
from $p$ with nonzero monodromy, specify also the residual line
character in condition (iv) of that theorem. It is the reduction
of the chosen subcharacter divided by $\bar\eps_p$, where the
subcharacter divided by $\eps_p$ has finite image on inertia.

Under these hypotheses the theorem constructs a global lift with
the indicated conditions and determinant, unramified outside the
chosen set. Its final assertion gives modularity of any lift with
those conditions in parallel weight two. We use the existence
assertion to change local types and the modularity assertion to
transport a prescribed lift over the destination field.

For clarity, at a potentially ordinary place of weight two the
cyclotomic line up to finite inertia is unique after a sufficiently
large finite extension. A second such line would give a repeated
weight. Over a Galois extension uniqueness makes the line descend.
At a special place away from $p$ take the kernel of monodromy.
These give the choices in condition (iv) for the local lifts used
below. The potentially ordinary set at $p$ is always the one
determined by those lifts.

\subsection{The dyadic places}

At a place $v\mid2$ suppose a parallel weight-two cusp of trivial
center is an unramified twist of $\St$. The local representation
$\rho_{\sigma,\iota}$ is an extension of an unramified character
by an unramified character times $\eps_2$. To see this, the
Iwahori-fixed case of \cite[Theorem~2.1.1(4)]{blggt} gives
semistability and nonzero monodromy. In the dual convention the
normalized Newton slopes differ by one by the monodromy relation
and sum to $-1$ by the determinant. The line $\ker N$ has slope
$-1$. The filtration jumps are $-1,0$ at each embedding. Weak
admissibility forces all jumps on the line to be $-1$, since their
average is at most $-1$. The line is admissible and the quotient
is crystalline of weight zero at all embeddings, hence unramified.
This description persists on every finite local extension.
The same argument after a finite extension gives potential
ordinarity for weight-two special parameters at an odd coefficient
prime.

\begin{prop}[Propagation across a congruence]\label{pr:prop}
Let $\sigma_1,\sigma_2$ be non-CM parallel weight-two cusps over
$F$ with finite-order centers and isomorphic residual representations
at a common coefficient place over $p$. Let $J/F$ be totally real.
Assume one of the following.
\begin{enumerate}
\item $p>2$, the common reduction remains absolutely irreducible
on $G_{J(\zeta_p)}$, and for $p=5$ the projective image there
contains an element of order greater than five.
\item $p=2$, the centers are trivial, both forms are unramified
twists of $\St$ at every dyadic place, and the common reduction
on $G_J$ is absolutely irreducible with nonsolvable image.
\end{enumerate}
Then $\sigma_1$ admits transfer to $J$ if and only if $\sigma_2$ does.
\end{prop}
\begin{proof}
Suppose $\sigma_1$ has the transfer. Its system gives residual
modularity over $J$ for the restriction of $\rho_{\sigma_2,\iota}$.
In the first case use this restriction itself for the determinant,
local lifts, types and lines just described. It is unramified
outside a finite set and is de Rham with the required weights.
The specified set includes all places above $p$ and all ramification
of the lift. Breuil--Diamond gives modularity over $J$.

In the second case apply Allen \cite[Theorem~5.2.1]{allen} with
$k_\tau=2$, $w_\tau=0$. The determinant is cyclotomic and totally
odd. The preceding filtration gives an unramified quotient at
every dyadic place. Nonsolvability rules out abelian restriction
to a quadratic CM extension, so hypothesis (5) holds. The transfer
of $\sigma_1$ is nearly ordinary at every place over two, since
its unramified special twists have unit ordinary eigenvalues
\cite[\S2.2.3]{allen}. This supplies hypothesis (6). Allen's
theorem gives modularity of the restriction.

In both cases the all-place comparison above identifies the
transfer, and interchanging the two forms gives the converse.
\end{proof}

\section{Preparing the two weight-two forms}\label{sec:prepare}

We now fix a non-CM parallel weight-two cusp $f$ over $K$ with
finite-order central character, and the given totally real
extension $L/K$.

\subsection{A form that transfers to every totally real field}

\begin{lem}\label{lem:seed}
The elliptic curve $E_0:y^2=x^3-6x+7$ over $\Q$ is modular over
every totally real number field, and gives compatible non-CM
weight-two cusps over these fields.
\end{lem}
\begin{proof}
The discriminant is $-7344$ and $c_4=288$, so the curve has
multiplicative reduction with discriminant valuation one at $17$.
The Tate curve description over an unramified extension gives
a nontrivial transvection on $E_0[3]$, since the valuation of the
Tate parameter is prime to three. At $13$ the curve has eleven
points including infinity. The Frobenius polynomial $X^2-3X+13$
has discriminant $-43$, a nonsquare modulo three. In particular
the residual image over $\Q$ has no invariant $\F_3$-line.
Conjugating the transvection to one with a different fixed line
therefore gives both elementary unipotent subgroups in a suitable
basis. The image contains $\SL_2(\F_3)$.

Fix a complex conjugation $c$ and use its eigenbasis, in which it
acts by $\operatorname{diag}(1,-1)$. For each elementary unipotent
$U$ choose a lift $x\in G_\Q$ with image $U$. Then $cxcx^{-1}$
has image $U^{-2}$. Both $c$ and $xcx^{-1}$ fix the normal closure
of any totally real field $D$, and their product fixes $\zeta_3$.
Thus the image of $G_{D(\zeta_3)}$ contains both elementary
subgroups. Apply Freitas--Le Hung--Siksek
\cite[Theorem~3]{flhs} over $D$. Multiplicative reduction excludes
CM. The Tate modules restrict compatibly, giving the asserted
matching at every place.
\end{proof}

\subsection{A common special condition above two}

Let $g$ be the form of Lemma~\ref{lem:seed} over $K$.
First pass to a totally real abelian extension $K_0/K$ killing
both central characters. Their real signs are trivial in weight
two. The forms stay cuspidal by strong irreducibility. Choose a
large odd prime $b>5$ of good reduction for both systems, with
residual images containing $\SL_2(\F_b)$ even after restriction
to $K_0L$. Enlarge $K_0$ by a totally real solvable Galois
extension making both residual representations trivial locally at
every dyadic place. This is possible by
\cite[Lemma~A.2.1]{blggt} applied to the finite local splitting
fields with real places split. Passing to the Galois closure over
$K$ still gives a solvable group since the kernel over $K_0$ embeds
in a product of the conjugate solvable groups. Triviality of the
local restrictions persists. Take a further totally real quadratic
extension split at every dyadic place, for instance by compositing
with a fresh real quadratic field of $\Q$ split at two. The
resulting $F/K$ is solvable Galois and both $[F:\Q]$ and the
number of dyadic places of $F$ are even.

Put $J=FL$. The residual images still contain $\SL_2(\F_b)$
over $J(\zeta_b)$ by perfectness and solvability. Over $F$ apply
the existence assertion of Breuil--Diamond at $b$ to each form
with determinant $\eps_b$, retaining the old types outside two.
At each dyadic place take the Tate representation for the $b$th
power of a local uniformizer. Its residual extension class is
zero by Kummer theory and $\bar\eps_b$ is trivial there by the
residual determinant. Its monodromy is nonzero and its semisimple
inertia is trivial. These are lifts of the required local
reductions. At places above $b$ use the existing weight-two lifts.

This gives two forms with trivial center, both unramified twists
of $\St$ at all dyadic places. A special place excludes CM.
By Proposition~\ref{pr:prop} the two congruences preserve the
transfer property to $J$. In particular the modified form from
$g$ has this property.

\section{Two auxiliary places}\label{sec:marks}

Fix a nonempty finite set $S$ of odd finite places of $F$ containing
the ramification of the two modified forms away from two. Choose
a product $U_S$ of principal congruence subgroups deep enough for
both forms to have fixed vectors. We keep these depths throughout.
Preserving the old inertia and monodromy preserves the conductor
exponents, so the newvector theorem \cite{cass} gives invariants
at these same depths after each modification.

Form the finite narrow ray quotient of the finite idèle group by the totally positive principal idèles, squares and
\[
                   \det U_S \prod_{v\notin S}\mathcal O_v^\times.
\]
Choose a finite nonempty list \(W\) of odd primes outside \(S\) whose uniformizers generate this quotient. This follows from the ray class theorem and Chebotarev. The quotient involves only \(F,S,U_S\). In particular it is independent of the division places yet to be chosen.

Let $B$ consist of $2,3,5$, the rational primes under $S$ and
all primes ramified in $F$ or $J$. Take a finite Galois extension
$M/F$ containing the normal closure of $J/F$, fourth roots of
unity, the $p$th roots of unity for odd $p\in B$, and every
quadratic extension of $F$ unramified at finite places outside
$S$ and the dyadic places. The latter list is finite by the
finiteness of the class group and the unit group modulo squares.
We avoid $W$ for the two new places and take both inertia orders
larger than
\[
          2[F:\mathbb Q]+1,\qquad
          \max_{v\in W}(\#k_v+1) .
\]

\begin{lem}\label{lem:insert}
Two auxiliary places $\qfr_i$ of absolute degree one can be
chosen with residue primes $Q_i$ and odd prime inertia orders
$t_i$, all four rational primes distinct. At each place both
forms can be modified by a congruence in characteristic $t_i$
to have the same tame dihedral type. The modifications preserve
transfer to $J$ in both directions and preserve the previous
types elsewhere.
\end{lem}
\begin{proof}
One insertion step proceeds as follows on the current pair. Choose a fresh large prime $t$ outside $B$, previous auxiliary characteristics and the ramification of $M$, split completely in the coefficient fields of the current pair, with \(t>[M:F]\), \(t>5\). By \cite[Corollary~2.3]{dd} both residual images contain \(\mathrm{SL}_2(\mathbf F_t)\) and are defined over \(\mathbf F_t\). Both determinants are the residual cyclotomic character. The two projections of the image of \(G_{M(\zeta_t)}\) are exactly \(\mathrm{SL}_2(\mathbf F_t)\) by the coset argument and perfectness.

There is an element of \(G_M\) with cyclotomic value \(-1\bmod t\) and \emph{both} traces zero. Indeed the cyclotomic character there is surjective by unramifiedness at $t$. The joint projective image of \(G_{M(\zeta_t)}\) is subdirect in two copies of \(\mathrm{PSL}_2(\mathbf F_t)\). By simplicity and Goursat it is the product or the graph of an automorphism. In the product case multiply any pair of determinant \(-1\) in the desired fiber by an element of this subgroup to arrange both projective coordinates equal to the class of \(\mathrm{diag}(1,-1)\). In the graph case the projective pair \((x,y)\) of any lift in that fiber normalizes the graph. Thus the conjugation actions of $x$ and $y$ on the two simple groups are intertwined. Arrange $x$ equal to the same projective involution by the first projection. Its conjugation action has order two, as does that of $y$. The action of \(\mathrm{PGL}_2(\mathbf F_t)\) on \(\mathrm{PSL}_2(\mathbf F_t)\) by conjugation is faithful, as seen from the two elementary unipotent groups. Thus $y$ is a nonidentity involution too. In odd characteristic every such projective involution has trace-zero lifts.

By Chebotarev choose a prime \(\mathfrak q\) of $F$ of absolute degree one with this Frobenius conjugacy class in the joint finite extension. Degree bigger than one has density zero among primes of $F$. Write $Q$ for its rational prime, avoiding all earlier primes, $B$ and $t$. Then
\[
 \mathfrak q\text{ splits completely in }M,\quad Q\equiv 1\bmod4,\quad Q\equiv -1\bmod t.
\]
Both local reductions are unramified with Frobenius eigenvalues \(1,-1\). Choose a tame inertial character \(\theta\) of order $t$, equivalently a character of \(\mathbf F_{Q^2}^\times/\mathbf F_Q^\times\). Its Frobenius conjugate is its inverse. Give tame inertia the characters \(\theta,\theta^{-1}\) and arithmetic Frobenius the matrix
\[
                 \begin{pmatrix}0&-Q\\1&0\end{pmatrix}.
\]
This is a continuous local lift in the dual convention with cyclotomic determinant, zero monodromy and the required reduction. Use one coefficient embedding for both forms. Breuil--Diamond \cite[Th\'eor\`eme~3.2.2]{bd} at $t$ over $F$ inserts that same type on both forms. Retain all other old types and good reduction at $t$, with no new ramification elsewhere. The congruences preserve success over $J$ since the image over \(J(\zeta_t)\) contains \(\mathrm{SL}_2(\mathbf F_t)\).

Perform the step twice, adjoining \(\zeta_{Q_1}\) to $M$ before choosing \(t_2\). All four rational primes \(Q_1,t_1,Q_2,t_2\) are distinct. Further,
\[
                  (Q_1/Q_2)=(Q_2/Q_1)=1
\]
by quadratic reciprocity. The auxiliary coefficient primes are chosen sequentially so the large-image assertion is applied to fixed forms each time.
\end{proof}

\section{Residual images at every coefficient prime}\label{sec:residual}

\begin{prop}\label{pr:every}
Consider all parallel weight-two cusps over $F$ of trivial center
with the two auxiliary types, unramified special twists at every
dyadic place, and unramified outside these places and $S$.
Every member satisfies the image conditions of
Proposition~\ref{pr:prop} for $J/F$ at every coefficient prime.
\end{prop}
\begin{proof}
A special local component excludes CM. Write $D$ for the normal
closure of $J/F$. Write $R$ for any reduction in characteristic $p$. At a prime \(\mathfrak q_i\) with \(p\notin\{Q_i,t_i\}\), inertia still acts with distinct eigencharacters and Frobenius exchanges their two lines. The projective inertia order is \(t_i>5\). This follows by local-global compatibility away from $p$ and the prime-to-$p$ order of inertia. There is always at least one such i. Since \(\mathfrak q_i\) splits in $J$ and its normal closure $D$ over $F$, the restriction to \(G_D\) is absolutely irreducible. The same local argument proves irreducibility before global semisimplification.

\smallskip
\noindent\emph{Small primes and the two residue primes.}
For odd $p$ in $B$, \(\mathfrak q_i\) splits in \(J(\zeta_p)\) as well. In particular $p$ equal to 5 meets the extra projective image requirement. For \(p=Q_j\), take the other i. The prime \(\mathfrak q_i\) splits completely in the quadratic subfield of \(J(\zeta_p)/J\), since $p$ is unramified in $J$ and the Legendre symbol is 1. Thus the restriction to this quadratic subfield is irreducible. If the restriction to the full cyclotomic extension were reducible, it contains the non-scalar inertia with two distinct eigenlines at \(\mathfrak q_i\). By normality and irreducibility over $J$ its invariant lines would be exactly these two, permuted transitively by \(G_J\). Their permutation character factors through the cyclic cyclotomic group, contradicting irreducibility on the unique quadratic subextension.

\smallskip
\noindent\emph{The remaining odd primes.}
For odd $p$ outside \(B\cup\{Q_1,Q_2\}\), including either \(t_j\), suppose \(R|_{G_{J(\zeta_p)}}\) reducible. Then \(G_{D(\zeta_p)}\), normal in \(G_F\), fixes a line and contains the non-scalar inertia at the usable \(\mathfrak q_i\). As above \(G_F\) permutes the resulting two lines transitively. Let \(\eta\) be the quadratic permutation character. At both auxiliary places the characteristic-zero inertia has odd order. Its reduction has odd order as well, including the possible unipotent image in characteristic \(t_j\). Hence \(\eta\) is unramified. At $p$ it is unramified by \cite[Proposition~2.2(iii)]{dd} since $p$ is unramified in $F$, prime to the level, greater than 2 and different from 3. Indeed line permutation gives the required dihedral self-twist, and the two weights in the local Fontaine--Laffaille calculation are 0 and 1. Thus \(\eta\) is among the quadratic characters killed in $M$. Yet at \(\mathfrak q_i\) the two lines must be the distinct inertia eigenlines, so Frobenius exchanges them, impossible by splitting.

\smallskip
\noindent\emph{Characteristic two.}
For $p$ equal to 2, suppose the image on \(G_J\) is solvable. An absolutely irreducible finite solvable subgroup of \(\mathrm{GL}_2(\overline{\mathbf F}_2)\) is projectively dihedral by Dickson's classification, as recalled in \cite[Introduction]{allen}. Hence \(G_D\) preserves an unordered pair of lines. This pair is unique, since inertia of odd order \(t_i\) must fix each member. By normality \(G_F\) preserves the pair. Its nontrivial permutation character is unramified outside $S$ and the dyadics by odd inertia at both auxiliary primes. Again the forced exchange contradicts splitting in $M$. This proves all assertions needed in Section~\ref{sec:transport} at every $p$.
\end{proof}

\section{A connected quaternionic Hecke module}\label{sec:quaternion}

Let $H$ be the quaternion algebra over $F$ ramified exactly at the real and dyadic places and \(\mathfrak q_1,\mathfrak q_2\). The cardinality is even by Section~\ref{sec:prepare}. Put \(G=H^\times\). Use the quotient
\[
               X=G(F)\backslash G(\mathbf A_{F,f})/\mathbf A_{F,f}^\times.
\]
This compact quotient corresponds to trivial archimedean representation and trivial center. Outside $S$ take maximal order unit groups $V$. Prescribe a character \(\xi\) of $V$ trivial except at the two auxiliary primes, there the one-dimensional inflations from residue units of the chosen characters \(\theta_i\) in the local Jacquet--Langlands convention. Either Frobenius conjugate works. The depth-zero formulas here are the usual local Jacquet--Langlands and Bushnell--Henniart §33, see \cite[Proposition~10.18 and Theorem~14.3]{oi}. In detail, extend the character trivially on the center to \(F_v^\times\mathcal O_{H_v}^\times\) and induce across the index-two inclusion in \(H_v^\times\). Conjugation by a uniformizer exchanges the distinct residue characters, so the induction is irreducible and is the only irreducible of trivial center containing this unit character. Its Weil parameter has the prescribed inertial pair, the rectifying twist being unramified. At dyadic places unit invariants give exactly unramified twists of Steinberg. Thus Jacquet--Langlands \cite{jl} identifies the spectrum with the family of Proposition~\ref{pr:every}. Norm characters are excluded by either auxiliary unit character.

Take the level $U_S$ from Section~\ref{sec:marks} and combine it
with $V$ outside $S$, writing $U=U_S V$. Extend $\xi$ trivially
on $U_S$. Let $\mathcal H$ be the space of functions on $X$
transforming on the right by $\xi$ under $U$. We use the finite
double quotient $X/U$ to index coordinates. The norm groups of
the maximal order units are all local unit groups, also at
division places. Thus the ray quotient of Section~\ref{sec:marks}
is unaffected by the new places.

\begin{lem}\label{lem:connected}
The spherical operators at $W$ connect the double-coset coordinates
of $\mathcal H$.
\end{lem}
\begin{proof}
The character at the two division places gives a line on every double coset. Indeed stabilizers modulo center are finite by definiteness and discreteness of rational points in the full adelic group modulo center. A nontrivial stabilizer action on the line would make the stabilizer order divisible by \(t_1\) or \(t_2\). A projective quaternion element of that prime order would have eigenvalue ratio a primitive root of that order in a field of degree at most \(2[F:\mathbb Q]\), contradicting the choice of the primes. Hence the normalized characteristic functions of the cosets with their line character form an orthogonal basis, one vector per coset.

Before inserting the character, moves by the spherical \(T_v\) at \(v\in W\) connect the coordinates. In detail, products of the elementary double cosets, compact elements and the center generate the local full groups at \(W\) by elementary divisors. To bring any finite adele into the identity orbit, first match its norm using those places, the center, a rational quaternion by the Hasse--Schilling norm theorem, and compact groups away from \(W\), as the ray quotient allows. The remaining norm-one discrepancy can be corrected outside \(W\) by strong approximation \cite[Theorem~7.12]{pr} for the simply connected norm-one group, which is noncompact at a place of \(W\). Use the prescribed compact open neighborhoods in the restricted product outside \(W\). Any resulting factors at \(W\) are allowed. This proves the orbit assertion.

Each nonempty entry in the spherical move after insertion is a sum of at most \(\#k_v+1\) roots of unity of order dividing \(t_1t_2\). It cannot vanish. Group by the \(t_1\)-part; over the \(t_2\)-cyclotomic field a vanishing relation forces all \(t_1\) coefficients to coincide. Some coefficient is absent since there are fewer terms than \(t_1\). Each coefficient would therefore vanish, which is impossible for a nonempty sum of fewer than \(t_2\) many \(t_2\)-th roots, by the same argument. Connectivity persists.
\end{proof}

\begin{thm}[Weight-two base change]\label{th:two}
Theorem~\ref{th:main} holds for every non-CM cusp of parallel
weight two and finite-order central character.
\end{thm}
\begin{proof}
For good $v$ outside the specified places use the integral double-coset operator \(T_v\) of \(\mathrm{diag}(\varpi_v,1)\). Its entries in these coordinates are sums of roots of unity. It is self-adjoint because inverse double cosets agree modulo center. The joint eigencharacters distinguish the cusps by multiplicity one and the fixed center.

Under every complex embedding the character values remain roots
of unity. The double-coset basis stays orthogonal with positive
weights given by the coset measures. Lemma~\ref{lem:connected}
and Theorem~\ref{th:projector} give a finite congruence path
between the two modified forms. Indeed both have vectors at this
level by the type and conductor choices. The path has length at
most $|X/U|-1$.

For an edge above $p$, omit also the finitely many places over
$p$ when comparing Frobenius polynomials. Traces are congruent
by \eqref{eq:cong} and determinants agree by the fixed center.
Chebotarev and Brauer--Nesbitt give isomorphic semisimplified
residual representations. Proposition~\ref{pr:every} gives
absolute irreducibility and the remaining image conditions.
Proposition~\ref{pr:prop} now passes transfer to $J$ along every
edge, starting with the modified elliptic form.

Reverse the two insertions and the initial dyadic modification.
The prescribed representation over $F$ therefore transfers to
$J$. Since $J/L$ is solvable Galois and the original representation
remains irreducible over $J$, apply \cite[Lemma~2.2.2]{blggt}
to its restriction to $G_L$. The comparison in
Section~\ref{sec:transport} gives all local parameters and
non-CM cuspidality over $L$.
\end{proof}

\section{General weights and reduction on the norm-one group}\label{sec:weights}

Return to the prescribed $\pi$ of Theorem~\ref{th:main}. If it is
CM, write it as quadratic automorphic induction of a character
from a CM extension $H/K$. Since $L$ is totally real, $LH/L$
is quadratic. Induce the character pulled back by the norm from
$LH$ to $H$. Its two archimedean characters remain distinct, so
the induction is cuspidal. The Mackey restriction formula gives
\eqref{eq:target}, including at split places. Henceforth assume
$\pi$ is non-CM.

By twisting we may assume that the central character is finite and the real parameters are unitary with no radial shifts. To remove half the radial exponents of the central character, their products on units become trivial on squares of a finite-index unit subgroup. This suffices to globalize the exponents without sign, by Chevalley's congruence theorem for units and extension of characters of the idele class group. Indeed impose triviality on a congruence subgroup of finite units whose global units lie in the indicated kernel. The residual quotient after imposing archimedean and finite unit data is finite by ray class finiteness. Restore the twist by norm on the output. See also \cite[Lemma~2.3.1]{pat}.

\subsection{Reduction of the weight representation}

Choose a totally real quadratic extension $A/K$, so \([A:\mathbf Q]\) is even. Quadratic base change gives a cusp \(\pi_A\). It has no CM. Indeed \(\operatorname{Ad}\pi=\operatorname{Sym}^2\pi\otimes\omega_\pi^{-1}\) is cuspidal by Gelbart--Jacquet \cite{gj}. Its quadratic base change is cuspidal since a rank-three cusp cannot have a nontrivial quadratic self-twist by determinants. At good places this base change is \(\operatorname{Ad}(\pi_A)\), so the latter is cuspidal by uniqueness of the isobaric decomposition. The same argument applies with any totally imaginary quadratic extension of $K$ in place of $A$.

Fix an odd prime $p$ and an identification \(\overline{\mathbf Q}_p\simeq\mathbf C\). We will choose $p$ sufficiently large in Section~\ref{sec:adjoint}. Over $A$ take the quaternion algebra $H$ ramified exactly at the real places. Write \(G=H^\times\), \(G^1=\ker(\operatorname{nrd})\). Jacquet--Langlands gives a quaternionic form of the prescribed weights. Restrict it to \(G^1\), after a finite adelic right translation making the restriction nonzero. Concretely use the finite-adelic function with values in the dual of the infinity representation, with left rational transformation and compact open invariance on the right. Translation changes only finitely many spherical conditions. On \(G^1\) its weight representation $W$ is algebraic, a tensor of symmetric powers of degrees \(k_\tau-2\) at all embeddings of $A$, with the corresponding dual convention. There are no fractional determinant powers on this group.

Outside finitely many places including those over $p$ take the unnormalized spherical operator \(C_v\) for \(\mathrm{diag}(\varpi_v,\varpi_v^{-1})\) on the norm-one group. It has eigenvalue
\begin{equation}\label{eq:adj1}
q_v\left(a_v/b_v+1+b_v/a_v\right)-1
\end{equation}
where \(a_v,b_v\) are the Satake parameters of \(\pi_A\). Indeed the same double coset for the full group has representatives of determinant one giving exactly the norm-one cosets, since the diagonal units in the intersection of the two maximal compact groups give all unit determinants. For the full group its operator is \(T_v^2 S_v^{-1}-(q_v+1)\), for \(S_v\) the central uniformizer translation. This proves both \eqref{eq:adj1} and compatibility with restriction.

The norm-one quotient at fixed open compact level has finitely many points. The equations giving $W$-valued functions are algebraic over a number field since $W$ is algebraic on \(G^1\), and the operators are defined over the same field by finite sums. Hence choose a common eigenvector $h$ over a number field with the given eigenvalues. For example, the operator algebra on this finite-dimensional space is generated by a finite sublist, whose simultaneous eigenvector equations are algebraic. Interpreting $W$ at $p$ by the chosen identification, put
\[
                       h_p(x)=W_p(x_p)^{-1} h(x)
\]
with the convention \(h(\gamma x)=W(\gamma)h(x)\) for rational \(\gamma\). This is left invariant. It is continuous on a compact quotient, so rescaling gives integral values and nonzero reduction. The operators away from $p$ commute with this change. After reduction, take a linear coordinate nonzero somewhere. This gives a scalar locally constant function \(\bar h\) on \(G^1(A)\backslash G^1(\mathbf A_{A,f})\), eigen for \eqref{eq:adj1} modulo $p$. No assumption about the parity of the various weights entered the construction.

\subsection{Extension to the full group}

We need a scalar function on the full quaternion group with the same residual eigenvalues. Here one should not quotient by the finite-adelic center. Choose a compact open product \(U_0\subset G(\mathbf A_{A,f})\) whose norm-one subgroup fixes \(\bar h\). Put
\[
 E_0=U_0\cap\mathcal O_A^\times
\]
using rational central units. This has finite index in the units. By Chevalley's theorem on units \cite{chev}, shrink to a compact open product \(U\subset U_0\) such that all global units in \(\operatorname{nrd}(U)\) belong to \(E_0^2\). If \(x,y\) are norm one and \(y=\gamma x u\) with \(\gamma\in G(A), u\in U\), then \(\operatorname{nrd}(\gamma)\) is a unit in this group. Write it as \(e^2\) with \(e\in E_0\). Now \(y=(\gamma/e)x(eu)\), so \(\bar h(y)=\bar h(x)\). Consequently \(\bar h\) descends to the image of the norm-one quotient in the finite double quotient \(G(A)\backslash G(\mathbf A_{A,f})/U\). Extend by zero off this image. Membership in this image is unchanged by right multiplication by elements of norm one, by testing the reduced norm modulo rational reduced norms and \(\operatorname{nrd}(U)\). Thus the extended function remains an eigenfunction for \eqref{eq:adj1} outside the enlarged finite exceptional set.

Integral scalar functions on this last finite set are free over the coefficient integers and reduce onto all functions modulo $p$. The image algebra generated by the commuting operators \(C_v\) on this lattice is finite torsion-free. The residual system therefore lifts to a characteristic-zero system by the Deligne--Serre lifting lemma. Explicitly take a minimal prime inside the kernel of the residual eigencharacter. Torsion-freeness forces this minimal prime to lie over zero. The resulting order in a finite field extension has a prime of its normalization over the given residue point, and one chooses the coefficient embedding lifting that residue embedding. Faithfulness over the fraction field ensures this character occurs. Decompose the characteristic-zero functions into automorphic representations with trivial infinity component on $H$. The central character is allowed to vary and has finite order. A constituent realizing the eigenvalues either factors through reduced norm or transfers to a parallel weight-two Hilbert cusp $g$. We exclude the first case in Section~\ref{sec:adjoint}.

\section{Identifying the projective reduction}\label{sec:adjoint}

Fix a totally imaginary quadratic extension $N/K$. Write
\[
             J=AL,\qquad B=LN,\qquad C=JN.
\]
Choose a unitary Hecke character \(\Phi\) of $N$ with pure angular exponents congruent to \(k_v\bmod 2\) above $v$. This again follows from the unit criterion, since the totally positive $K$-units have finite index in the $N$-units. Define
\[
                       P=\mathrm{BC}_{N/K}(\pi)\otimes\Phi^{-1}.
\]
It is a regular $C$-algebraic cusp. Indeed subtracting the angular half-exponents from the distinct complex parameters \(\pm(k_v-1)/2\) leaves two half-odd-integral exponents. The polarizing character over $K$ is \(\omega_\pi(\Phi|_{C_K})^{-1}\), since \(\Phi\Phi^c\) is the pullback of its restriction by norm. Its real signs are trivial by parity. Thus the associated Galois multiplier is totally odd. Write $s$ for the compatible system of $P$, as in \cite[Theorem~2.1.1]{blggt}.

The adjoint system \(\operatorname{Ad}^0 s\) (action on traceless endomorphisms) is regular and strongly irreducible. Here are details. Each two-dimensional member of $s$ is irreducible, since a sum of two geometric characters would give the same good parameters as an isobaric sum of Hecke characters by algebraicity of de Rham characters, contradicting cuspidality. It has no quadratic self-twist by Chebotarev and multiplicity one since $P$ has none by Section~\ref{sec:weights}. Its projective image is infinite by distinct Hodge--Tate weights. Its connected projective Zariski closure is reductive, since the unipotent radical of the full linear closure has nonzero fixed vectors, hence acts trivially by irreducibility. A proper positive-dimensional connected reductive subgroup of \(\mathrm{PGL}_2\) is a torus. Its normalizer would preserve two lines, giving reducibility or a quadratic self-twist. Thus the projective image remains dense on every finite extension, proving the claim. Regularity follows since the three weights are \(0,\pm(k_v-1)\). Weak compatibility follows by applying the adjoint representation to the good polynomials and crystalline members.

\begin{prop}\label{pr:projective}
For a suitable prime $p$ the scalar constituent above is a
non-CM weight-two cusp $g$ over $A$. On $G_C$ the residual
representations of $P$ and $g$ agree up to a finite character.
\end{prop}
\begin{proof}
Apply \cite[Proposition~5.3.2]{blggt} to this system restricted to $C$. Choose \(p>7\) from its density-one set, split completely in the normal closure of $C$, sufficiently large for the Hodge--Tate weights of $P$ and outside the ramification of $P$. Then
\begin{equation}\label{eq:adj2}
\operatorname{Ad}^0 \bar s|_{G_{C(\zeta_p)}}
                       \text{ is absolutely irreducible}.
\end{equation}
Indeed take the lattice of traceless endomorphisms of a stable lattice. A reducible reduction of $s$ would give an invariant line of nilpotent endomorphisms. The chosen member of $s$ is crystalline in the Fontaine--Laffaille range, hence potentially diagonalizable by \cite[Lemma~1.4.3]{blggt}. This persists upon restriction. The prime can depend on $N$.

Apply Section~\ref{sec:weights} for this $p$. For a norm character the eigenvalue of \(C_v\) is \(q_v(q_v+1)\), giving adjoint trace \(q_v+1+q_v^{-1}\) by \eqref{eq:adj1}. This is the trace of \(1\oplus\epsilon\oplus\epsilon^{-1}\). For the weight-two option it gives the adjoint trace for $g$. Restrict these polynomial comparisons to $C$. At good places the eigenvalues \(1,x,x^{-1}\) of an adjoint are determined as a multiset by their trace, since the determinant is one and the trace of the inverse is the same. Therefore the trace congruences give polynomial congruences after all residue-degree powers. The projective parameters of \(P|_C\) here mean restrictions of its local parameters, equal projectively to those of \(\pi_A\) on $C$. Chebotarev and Brauer--Nesbitt now exclude norm characters by \eqref{eq:adj2}, and give
\begin{equation}\label{eq:adj3}
\operatorname{Ad}^0\bar r_g|_{G_C}
                         \simeq\operatorname{Ad}^0\bar s|_{G_C}.
\end{equation}
In particular $g$ is non-CM, since a dihedral adjoint preserves a line. Its restriction to \(G_{C(\zeta_p)}\) is residually irreducible by \eqref{eq:adj2}. The two reductions in \eqref{eq:adj3} are projectively equivalent. Indeed Schur's lemma makes an intertwining matrix a similitude for the nondegenerate trace pairing on \(\mathfrak{sl}_2\). Rescale it over the algebraic closure to determinant-one orthogonal. In odd characteristic the adjoint map identifies \(\mathrm{PGL}_2\) with this \(\mathrm{SO}_3\) (trivial kernel, injective differential and equal dimensions). Consequently
\begin{equation}\label{eq:adj4}
\bar s|_{G_C}\simeq\bar r_g|_{G_C}\otimes\chi
\end{equation}
for a finite residual character \(\chi\). Neither representation on $C$ has a nontrivial self-twist, since such an intertwiner spans a line in its adjoint for a nontrivial quadratic twist in odd characteristic.
\end{proof}

\section{Automorphy of the prescribed CM restriction}\label{sec:cm}

By Theorem~\ref{th:two}, $g$ has weight-two base change to $J$. We may use a further solvable extension to ensure a potentially diagonalizable witness for \eqref{eq:adj4}. By \cite[Lemma~A.2.1]{blggt}, take a totally real solvable Galois extension \(J'/J\) over which at all $p$-adic places the residual representation of $g$, the finite factor of its $p$-adic determinant and the residual cyclotomic character are locally trivial. Require global linear disjointness from the compositum over $J$ of $C$, the $p$-th roots of unity and the normal closures of the residual fields used in \eqref{eq:adj2}--\eqref{eq:adj4}. Require splitting at the real places. This imposes local containment only at the specified places. Put \(C'=J'N\). Then \eqref{eq:adj2} persists on \(G_{C'(\zeta_p)}\) and \(\zeta_p\notin C'\).

Over \(J'\) the base change of $g$ now supplies the residual modularity input of Breuil--Diamond \cite[Th\'eor\`eme~3.2.2]{bd}. In the dual convention use its actual determinant, the existing local lifts away from $p$, and the direct sums \(1\oplus\epsilon\) at places above $p$. These have the required determinant and trivial reduction, and prescribe crystalline ordinary types at every such place. The cyclotomic irreducibility requirement follows from \eqref{eq:adj2} and \eqref{eq:adj3}. The theorem supplies a weight-two cuspidal lift $h$ unramified at $p$ with potential ordinarity there. Its crystalline representations are potentially diagonalizable by \cite[Lemma~1.4.3(1)]{blggt}, after making the ordinary filtration visible over a finite extension. Its quadratic base change to \(C'\) stays cuspidal by residual irreducibility. The base change is unramified at $p$ and has Galois multiplier \(\det r_h\) on \(G_{J'}\).

Twist \(s|_{G_{C'}}\) by the inverse Teichmüller lift of \(\chi\) from \eqref{eq:adj4}. Its Galois multiplier changes by the transfer character as in \cite[Lemma~2.2.1]{blggt}, trivial on complex conjugations. Its residual multiplier agrees with that of the witness. Indeed on \(G_{C'}\) their quotient would be a self-twist, ruled out by \eqref{eq:adj2}, and at complex conjugation they are both odd. We now have a regular polarized representation over \(C'\), potentially diagonalizable at $p$, residually irreducible over the cyclotomic extension, with a potentially diagonalizably automorphic residual polarized pair. The finite twist preserves potential diagonalizability by passage to a finite extension. Since \(p>7\) and the dimension is two, \cite[Theorem~4.2.1]{blggt} applies. Untwist. Its automorphy descends for the \emph{specified} representation \(s|_{G_B}\) by \cite[Lemma~2.2.2]{blggt}, as \(C'/B\) is a tower of solvable Galois extensions and the restrictions are irreducible throughout.

The resulting cusp over $B$ matches the local restrictions of $P$. At good places use Frobenius, at omitted finite places compare using auxiliary coefficient primes as in Section~\ref{sec:transport}, using local-global compatibility for polarized regular algebraic cusps. At infinity Hodge--Tate labels and purity determine the characters. Restoring the twist by \(\Phi\circ\mathrm N_{B/N}\) gives a cusp $Y$ over $B$ matching the local restrictions of the original \(\pi\) at every place. It has no quadratic self-twist by projective density of $s$.

\section{Quadratic descent and the local signs}\label{sec:patch}

\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
Choose a sequence of totally imaginary quadratic \(N_i/K\) with the \(B_i=LN_i\) independent over $L$ and every finite place of $K$ split in some \(N_i\). At each step impose the next splitting, total negativity and ramification at a fresh prime unramified in $L$ and the previous compositum by weak approximation. The construction above gives \(Y_i\) over \(B_i\), invariant by the exact local prescription. Quadratic descent and fibers (\cite[Chapter~III, Theorem~4.2]{ac}) give two choices for each descent, differing by \(\eta_i\) of \(B_i/L\).

Each pair of these two-element sets intersects. Indeed the two base changes to \(B_iB_j\) are cuspidal by absence of quadratic self-twists and identical by local prescription. Given a descent of \(Y_j\), its base change to \(B_i\) is cuspidal since it is so after the further quadratic extension. It is therefore \(Y_i\) or \(Y_i\) twisted by the restriction of \(\eta_j\), by the cyclic fiber theorem. This gives the intersection. A descent of \(Y_1\) has no self-twist among the products of the \(\eta_i\), since restriction to \(B_1\) would give one for \(Y_1\), except for \(\eta_1\) itself which would force noncuspidal base change. Thus the first two pairs meet at one $X$. Every further pair must contain $X$, since otherwise it joins the other two points, which differ by \(\eta_1\eta_2\), impossible by independence. The common $X$ has exactly the prescribed parameters at all finite places by splitting. At each real place the two distinct conjugate characters over the complex numbers determine the discrete series. $X$ is non-CM by the result for \(Y_i\).

Restore the initial central-character twist by composing it
with the norm from $L$ to $K$. This commutes with the local
restrictions in \eqref{eq:target}. Strong multiplicity one
gives uniqueness.
\end{proof}

\end{document}